\documentclass[12pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=24mm,bottom=25mm,headheight=24pt,headsep=9mm,footskip=12mm]{geometry}
\usepackage{xcolor,fancyhdr,titlesec,booktabs,enumitem}
\usepackage{tikz}
\usepackage{hyperref}
\definecolor{ink}{HTML}{163249}
\definecolor{sea}{HTML}{006B68}
\definecolor{dim}{HTML}{43576B}
\definecolor{pale}{HTML}{ECF5F4}
\hypersetup{colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
pdftitle={A Quadratic Lehmer Bound from Radial Capacity},pdfauthor={Ma Yicen}}
\renewcommand{\headrule}{\hbox to\headwidth{\color{sea}\leaders\hrule height .65pt\hfill}}
\newcommand{\panel}[1]{\par\medskip\noindent\begingroup\setlength{\fboxsep}{9pt}\colorbox{pale}{\parbox{\dimexpr\linewidth-18pt\relax}{#1}}\endgroup\par\medskip}
\titleformat{\section}{\color{ink}\Large\sffamily\bfseries}{\textcolor{sea}{\thesection}}{.7em}{}
\titlespacing*{\section}{0pt}{1.1ex}{1.1ex}
\titleformat{\subsection}{\color{sea}\large\sffamily\bfseries}{}{0pt}{}
\titlespacing*{\subsection}{0pt}{1.2ex}{.4ex}
\newcommand{\lead}[1]{\textcolor{sea}{\sffamily\bfseries #1}\enspace}
\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\D}{\mathbb D}

\newcommand{\E}{\mathbb E}

\newcommand{\dd}{\mathrm d}

\newcommand{\cm}{\operatorname{cap}}

\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\titleblock}[2]{{\sffamily\bfseries\color{sea}\small #1\par}\vspace{2mm}
{\sffamily\bfseries\color{ink}\fontsize{22}{26}\selectfont #2\par}
\smallskip{\sffamily\color{dim} Ma Yicen \hfill 17 December 2026}\par\medskip}
\newtheoremstyle{note}{5pt}{5pt}{\normalfont}{}{\color{ink}\sffamily\bfseries}{.}{.4em}{}
\theoremstyle{note}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\begin{document}
\titleblock{NUMBER THEORY\quad / \quad PREPRINT}{A Quadratic Lehmer Bound\\from Radial Capacity}
\textbf{Abstract.}
For a nonzero algebraic number $\alpha$ of degree $d$ that is not a root of unity, we prove that
$d h_p(\alpha)>\sqrt{2/19}$ for every $2\le p\le\infty$, with $h_p$ the normalized $L^p$ Weil height.
The quadratic bound follows by inserting a disk of variable radius into the radial set in Dimitrov's construction and bounding the capacity of the union by Renggli's inequality.
Reciprocal pairs give the stated constant. This concerns the degree-times-height formulation of Fili and Miner and does not settle the classical $p=1$ problem.

\panel{\lead{Main result} For every nonzero nontorsion algebraic number $\alpha$ of degree $d$,
\[
 d\,h_p(\alpha)>\sqrt{\frac{2}{19}},
 \qquad 2\le p\le\infty.
\]
In particular, an algebraic unit with conjugates $\alpha_1,\ldots,\alpha_d$ satisfies
\[
 d\sum_{i=1}^d(\log|\alpha_i|)^2>\frac{2}{19}.
\]
The explicit bound is proved in Theorem~\ref{pair}.}

Fili and Miner formulated the $L^p$ versions of Lehmer's problem in \cite{FM}. Related earlier work of the author obtains the weaker quadratic constant $1/10$ \cite{Earlier}. Here the same radial-capacity argument is sharpened by combining the positive-part estimates for a unit and its inverse, and then by retaining only the outer segment from each pair of reciprocal conjugates on one ray.
We also give a tradeoff between Mahler measure and house; it describes a necessary concentration of conjugates in a hypothetical sequence with Mahler measure tending to one.

\lead{Scope} No assertion is made for $1\le p<2$, or about the optimal quadratic constant. The proof in this note does not depend on numerical certification.

\newpage
\section{Normalizations and the three inputs}
For $K=\Q(\alpha)$ and $d=[K:\Q]$, normalize the absolute values by those of $\Q$ and set, for $1\le p<\infty$,
\[
 h_p(\alpha)=\left(\sum_v\frac{[K_v:\Q_v]}{d}
          \big|\log|\alpha|_v\big|^p\right)^{1/p}.
\]
At infinity, use $\Q_v=\R$ and count a complex place twice. For $p=\infty$ take the supremum. Write $h=h_1/2$ for the usual absolute logarithmic height. For algebraic integers let $M(\alpha)$ be the Mahler measure of the minimal polynomial. Then $\log M(\alpha)=d h(\alpha)$.

A finite place above $\ell$ at which $|\alpha|_v\ne1$ already gives $d h_p(\alpha)\ge\log2$. Indeed, with ramification index $e$ and residue degree $f$, its contribution gives the lower bound $(d/e)^{1-1/p} f^{1/p}\log\ell$ for finite $p$, and $d\log\ell/e$ for $p=\infty$. For units the archimedean weights form a probability measure, so $h_p\ge h_2$ when $p\ge2$. It therefore suffices to consider units and $p=2$.

\subsection{Logarithmic capacity}
Write $\cm K$ for the logarithmic capacity of a compact plane set, normalized by $\cm\overline{\D}=1$. We use three standard properties \cite{Saff,Ren}.
\begin{enumerate}[leftmargin=1.65em,itemsep=4pt,topsep=2pt]
\item Capacity is monotone, homogeneous, continuous under decreasing compact limits, and equals the transfinite diameter
\[
 \lim_{q\to\infty}
 \max_{z_1,\ldots,z_q\in K}
 \prod_{i<j}|z_i-z_j|^{2/(q(q-1))}.
\]
\item For a full continuum, the exterior map to the exterior unit disk has leading coefficient of modulus $1/\cm K$ at infinity.
\item Renggli's inequality is
\[
 \cm(A\cup B)\cm(A\cap B)\le \cm(A)\cm(B).
\]
\end{enumerate}
The arithmetic input is the integral square-root series from Dimitrov's proof. We give its short determinant argument in Sections~\ref{hankel}--\ref{dimitrov}.

\newpage
\section{A variable disk under a radial set}
For $\beta_1,\ldots,\beta_N\ne0$ put
\[
 K(\boldsymbol\beta)=\bigcup_{j=1}^N[0,\beta_j],\qquad b_j=\log|\beta_j|.
\]
We retain repeated directions and vertices. Write $x_+=\max(x,0)$.

\begin{lemma}\label{disk}
For every real $t$,
\begin{equation}\label{shift}
 \log\cm K(\boldsymbol\beta)+t
 \le 2\sum_{j=1}^N\log\cosh\left(\frac{(t+b_j)_+}{2}\right)
 \le \frac14\sum_{j=1}^N(t+b_j)_+^2 .
\end{equation}
The second inequality is strict if any $t+b_j>0$.
\end{lemma}
\begin{proof}
For $R\ge1$, the map $z\mapsto z+1/z$ takes the exterior of $\overline{\D}\cup[1,R]$ conformally onto the complement of $[-2,R+R^{-1}]$, with leading coefficient one at infinity. The capacity of this interval is its length divided by four. Thus
\[
 \cm(\overline{\D}\cup[1,R])=\frac{R+R^{-1}+2}{4}
 =\cosh^2\left(\frac{\log R}{2}\right).
\]
Enlarge $e^t K(\boldsymbol\beta)$ by the unit disk. Build the union one segment at a time, adjoining the disk together with each segment. Every intersection contains the unit disk and has capacity at least one. Renggli's inequality therefore bounds the capacity of the union by the product of the single-segment capacities. This proves the first inequality. For the second use $\log\cosh x\le x^2/2$, strictly for $x\ne0$.
\end{proof}

\panel{\lead{A useful special case} Suppose $\cm K\ge1$ and $\sum_j b_j=0$. For $t>0$, expanding the full squares in \eqref{shift} gives
\[
 4t< Nt^2+\sum_j b_j^2 .
\]
Choosing $t=2/N$ yields $N\sum_j b_j^2>4$. This uses the signed logarithms, including the vertices inside the disk.}

\begin{center}
\begin{tikzpicture}[scale=.88]
\begin{scope}[xshift=-4cm]
\foreach \a/\r in {0/1.65,45/1.05,97/1.26,141/.9,205/1.4,244/1.16,285/1.55,330/.88}{
\draw[ink,line width=.8pt] (0,0)--(\a:\r);\fill[sea] (\a:\r) circle (1.7pt);}
\draw[dim,dashed] (0,0) circle (1.18);
\node[below,font=\footnotesize] at (0,-1.6) {Disk radius $e^{-t}$};
\end{scope}
\draw[->,sea,thick] (-1.6,0)--node[above]{\small$\times e^t$} (1.4,0);
\begin{scope}[xshift=4cm,scale=.84746]
\filldraw[fill=pale,draw=sea,line width=.75pt] (0,0) circle (1.18);
\foreach \a/\r in {0/1.65,97/1.26,205/1.4,285/1.55}{
\draw[ink,line width=1.3pt] (\a:1.18)--(\a:\r);\fill[ink] (\a:\r) circle (1.8pt);}
\node[below,font=\footnotesize] at (0,-1.89) {Unit disk and remaining slits};
\end{scope}
\end{tikzpicture}
\end{center}

\newpage
\section{An integral series and its Hankel determinants}\label{hankel}
\begin{lemma}\label{polya}
Let $f(X)=\sum_{j\ge0}a_j X^j\in\Z[[X]]$ converge near $0$. Suppose $f(1/z)$ has a single-valued holomorphic extension to the complement of a finite radial set $K$ as in Lemma~\ref{disk}, including infinity. If $\cm K<1$, then $f$ is rational.
\end{lemma}
\begin{proof}
This is the P\'olya argument in the present setting. Enlarge $K$ slightly to a compact neighborhood $B$ of capacity less than one, using continuity from above. A positively oriented piecewise smooth Jordan curve $\Gamma$ surrounding $K$ can be chosen in $B\setminus K$. For example one can thicken the segments by a sufficiently small disk and take the outer boundary. By deforming a large circle,
\[
 a_j=\int_\Gamma z^j\,\dd\mu(z),\qquad
 \dd\mu(z)=f(1/z)\frac{\dd z}{2\pi i z}.
\]
Expanding both Vandermonde determinants under the integral gives
\[
 D_q=\det(a_{i+j})_{0\le i,j<q}
 =\frac1{q!}\int_{\Gamma^q}
 \prod_{i<j}(z_i-z_j)^2\prod_{i=1}^q\dd\mu(z_i).
\]
For some $\tau<1$, the transfinite diameter formula bounds $|D_q|$ by $\norm{\mu}^q\tau^{q(q-1)}/q!$ for all sufficiently large $q$, where $\norm{\mu}$ is total variation. Hence the integers $D_q$ eventually vanish.

For completeness put $D_0=1$ and choose the last $r$ with $D_r\ne0$. Let $\Lambda(X^j)=a_j$. There is a monic polynomial $B_r$ of degree $r$ with $\Lambda(X^jB_r)=0$ for $0\le j<r$. If $s\ge r$ were the first index with $\Lambda(X^s B_r)\ne0$, compute $D_{s+1}$ in the monic basis
\[
 1,\ldots,X^{r-1},\quad B_r,XB_r,\ldots,X^{s-r}B_r .
\]
The mixed blocks vanish. The last block vanishes above its antidiagonal and has constant nonzero antidiagonal $\Lambda(X^sB_r)$. This contradicts maximality of $r$. Thus the coefficients satisfy a fixed linear recurrence and $f$ is rational.
\end{proof}

\newpage
\section{The arithmetic radial set}\label{dimitrov}
Let $\alpha$ be a nontorsion algebraic integer of degree $d$ with conjugates $\alpha_1,\ldots,\alpha_d$. Put $A_j(X)=\prod_i(1-\alpha_i^jX)\in\Z[X]$.

\begin{lemma}[Dimitrov's construction]\label{arithmetic}
If $[\Q(\alpha^2):\Q]=d$, then
\[
 \cm K(\alpha_1^2,\ldots,\alpha_d^2,\alpha_1^4,\ldots,\alpha_d^4)\ge1 .
\]
\end{lemma}
\begin{proof}
We include the argument of \cite{Dim}. The identity $A_j(X)A_j(-X)=A_{2j}(X^2)$ first gives $A_2\equiv A_1\bmod 2$. Write $A_2=A_1+2B$. Subtracting $A_1(X)A_1(-X)$ from $A_2(X)A_2(-X)$ yields a multiple of four, since the mixed terms inside the factor two agree modulo two. Thus $A_4\equiv A_2\bmod4$.

As $A_2(0)=1$, we have
\[
 \sqrt{A_2 A_4}=A_2\left(1+4\frac{A_4-A_2}{4A_2}\right)^{1/2}
 \in\Z[[X]] .
\]
Indeed $4^j\binom{1/2}{j}$ for $j\ge1$ equals twice a signed Catalan number. The square root with constant term one is analytic near zero. After $X=1/z$ its possible branch points belong to the displayed radial set. The complement on the sphere is simply connected since this set is a finite tree. The branch extends throughout that complement.

If the capacity were below one, Lemma~\ref{polya} would imply rationality. But $A_2$ has simple roots by the degree hypothesis. No root is shared with $A_4$, since a common root would give two conjugate powers of heights $2h(\alpha)$ and $4h(\alpha)$, contradicting $h(\alpha)>0$. A rational square cannot have a simple zero.
\end{proof}

If the degree hypothesis fails, then $[\Q(\alpha):\Q(\alpha^2)]=2$, since $\alpha$ solves a quadratic over $\Q(\alpha^2)$. Replace $\alpha$ by $\alpha^2$ and halve $d$. The multiset of normalized numbers $d\log|\alpha_i|$, with probability weights $1/d$, has exactly the same distribution after this step. Indeed each squared conjugate occurs twice before removal of repetitions. Iterate until the hypothesis holds.

\newpage
\section{A first quadratic bound}
Take $\alpha$ a nontorsion unit. The signed random variable $X=d\log|\alpha_i|$, with $i$ uniform, satisfies $\E X=0$ and $Y=(\E X^2)^{1/2}=d h_2(\alpha)$. By the preceding reduction we may assume Lemma~\ref{arithmetic} applies. In the special case of Lemma~\ref{disk}, $N=2d$ and $\sum b_j^2=20\sum_i(\log|\alpha_i|)^2$. This already gives $40Y^2>4$.

\subsection{Keeping the positive parts}
Apply \eqref{shift} with $t=v/d$, $v>0$. The same argument for $\alpha^{-1}$ gives the estimate with the other sign. The positive left side forces strictness in the quadratic estimate. Hence
\begin{equation}\label{master}
 4v< \E\left[(v\pm2X)_+^2+(v\pm4X)_+^2\right]
 \qquad\text{for each choice of sign}.
\end{equation}
Averaging the two versions and using
\[
 \frac{(v+x)_+^2+(v-x)_+^2}{2}
   =v^2+x^2-\tfrac12(|x|-v)_+^2
\]
gives
\[
 4v< 2v^2+20Y^2-\tfrac12\E\big[(2|X|-v)_+^2+(4|X|-v)_+^2\big].
\]
For $c>0$ the function $z\mapsto(c\sqrt z-v)_+^2$ is convex on $[0,\infty)$. Above the breakpoint its second derivative is $cv/(2z^{3/2})$, and its first derivative joins zero continuously. Jensen's inequality therefore yields
\[
 4v<2v^2+20Y^2-\tfrac12(2Y-v)_+^2-\tfrac12(4Y-v)_+^2 .
\]
Set $v=2\sqrt2\,Y$. The first correction vanishes. After cancellation of $Y>0$ this becomes
\[
 8\sqrt2<(24+8\sqrt2)Y,\qquad
 Y>\frac{2}{2+3\sqrt2}.
\]
The normalization argument of Section~1 proves the result for all $p\ge2$ and all nonzero nontorsion algebraic numbers. This already proves the existence of a degree-independent lower bound in that range.

\newpage
\section{A constraint on the first moment}
For an algebraic unit set $m=\log M(\alpha)$, $H=d\log\max_i|\alpha_i|$, and keep $X$ from the preceding section. Then $\E X_+=m$ and $\max X=H$.

\begin{theorem}\label{trade}
Every nontorsion algebraic unit satisfies
\[
 3m+\sqrt{10\,\E X_+^2}>1,\qquad
 3m+\sqrt{10Hm}>1 .
\]
In particular, if $H\le B$, then
\begin{equation}\label{bounded}
 m>\frac{4}{(\sqrt{10B+12}+\sqrt{10B})^2}.
\end{equation}
\end{theorem}
\begin{proof}
In \eqref{master} with the positive sign, replace $X$ by $X_+$. Expanding gives
\[
 4v<2v^2+12vm+20\E X_+^2.
\]
When $m<1/3$, take $v=1-3m$ to get $(1-3m)^2<10\E X_+^2$. For $m\ge1/3$ the first assertion is immediate. The second follows from $X_+^2\le H X_+$. Solving the quadratic in $\sqrt m$ proves \eqref{bounded}.
\end{proof}

Thus $m\to0$ would force $\liminf Hm\ge1/10$. Application to the inverse gives the same conclusion at the opposite end of the logarithmic distribution. A useful equivalent parameter is $B_0=\log\max_i|\alpha_i|/h(\alpha)=H/m$, for which
\begin{equation}\label{ratio}
 m>\frac{1}{3+\sqrt{10B_0}} .
\end{equation}

\subsection{Why this does not settle the first moment}
For example a formal probability distribution of mass $1/d$ at each of $\sqrt d$ and $-\sqrt d$, with all remaining mass at zero, has second moment two and first absolute moment $2/\sqrt d$. This is only an illustration of the loss in passing between norms. No algebraic realization is asserted. The radial sets in \cite{IRZ} give a separate geometric obstruction to a uniform first-moment argument based solely on capacity at least one.

\newpage
\subsection{A stronger constant using reciprocal pairs}
For a reciprocal unit, the conjugates off the circle occur in pairs $\beta,1/\bar\beta$ on the same ray. This removes some of the segments in Lemma~\ref{arithmetic}. The improvement is small but gives a useful dependence on the proportion of conjugates off the unit circle.

\begin{theorem}[Uniform bound]\label{pair}
If $\alpha$ is a reciprocal nontorsion algebraic unit and $r$ is the proportion of its conjugates off the unit circle, then
\[
 d h_2(\alpha)>
 \frac{2}{3\sqrt r+\sqrt{10(2-r)}}\ge\sqrt{\frac2{19}} .
\]
Using Smyth's theorem, every nonzero nontorsion algebraic number satisfies $d h_p(\alpha)>\sqrt{2/19}$ for $2\le p\le\infty$.
\end{theorem}
\begin{proof}
Squaring when the degree halves preserves reciprocity, $r$ and the law of $X$. At the terminal stage keep the two power segments for each unit-circle root and each exterior root. The interior ones are contained in their exterior partners. There are then $d(2-r)$ listed segments, possibly with overlaps. Their positive log lengths sum to $6m$, and the sum of the squares is $10Y^2/d$ by reciprocity, where $Y=d h_2(\alpha)$.

Apply Lemma~\ref{disk} at $t=v/d$ as in \eqref{master}. By Cauchy--Schwarz,
\[
 m=\E X_+\le \sqrt{(r/2)(Y^2/2)}=\frac{\sqrt r}{2}Y.
\]
It follows that
\[
 4v<(2-r)v^2+6v\sqrt r\,Y+10Y^2.
\]
Divide by $v$ and choose $v=Y\sqrt{10/(2-r)}$. One more Cauchy--Schwarz inequality gives $3\sqrt r+\sqrt{10(2-r)}\le\sqrt{38}$.

If the unit is nonreciprocal, Smyth's theorem \cite{Smyth} gives $Y\ge d h_1(\alpha)\ge2\log\rho>0.56$, with $\rho$ the real root of $X^3-X-1$. Section~1 covers nonunits and all $p\ge2$.
\end{proof}

In particular, for reciprocal units $d\log\max_i|\alpha_i|=d h_\infty(\alpha)>\sqrt{2/19}$. The $p=\infty$ case of the existence statement was already known from Dimitrov's theorem.

\section*{Provenance and verification}
This preprint was developed and edited with AI assistance. The argument is mathematical rather than computational.
It has not been peer reviewed or formally verified. No claim of priority is made.


\small
\begin{thebibliography}{9}\setlength{\itemsep}{3pt}\setlength{\parskip}{1pt}
\bibitem{FM} P. Fili and Z. Miner, \href{https://doi.org/10.1016/j.jnt.2013.05.004}{Orthogonal decomposition of the space of algebraic numbers and Lehmer's problem}, \emph{J. Number Theory} \textbf{133} (2013), 3941--3981. See also \href{https://arxiv.org/abs/0911.1975}{arXiv:0911.1975}, Conjecture~1.
\bibitem{Dim} V. Dimitrov, \href{https://annals.math.princeton.edu/articles/22975}{The Schinzel--Zassenhaus conjecture}, \emph{Annals of Mathematics}, forthcoming. See \href{https://arxiv.org/abs/1912.12545}{arXiv:1912.12545}, proof of Theorem~1.
\bibitem{Ren} H. Renggli, \href{https://msp.org/pjm/1961/11-1/pjm-v11-n1-p26-p.pdf}{An inequality for logarithmic capacities}, \emph{Pacific J. Math.} \textbf{11} (1961), 313--314.
\bibitem{Saff} E. B. Saff, \href{https://www.math.vanderbilt.edu/saffeb/texts/230.pdf}{Logarithmic potential theory with applications to approximation theory}, \emph{Surveys in Approximation Theory} \textbf{5} (2010), 165--200.
\bibitem{IRZ} J.-W. M. van Ittersum, B. Ringeling and W. Zudilin, \href{https://doi.org/10.1017/S0004972721000654}{Hedgehogs in Lehmer's problem}, \emph{Bull. Aust. Math. Soc.} \textbf{105} (2022), 236--242.
\bibitem{Smyth} C. J. Smyth, \href{https://doi.org/10.1112/blms/3.2.169}{On the product of the conjugates outside the unit circle of an algebraic integer}, \emph{Bull. London Math. Soc.} \textbf{3} (1971), 169--175.
\bibitem{Earlier} Ma Yicen, \emph{A quadratic bound for logarithmic conjugates and two hedgehog problems}, preprint (2026), \href{https://doi.org/10.5281/zenodo.25286634}{doi:10.5281/zenodo.25286634}.
\end{thebibliography}
\end{document}